\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Whitney's Ear Decomposition Theorems, Block--Cut Decomposition, and Robbins' Strong Orientation Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 29, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{EarDecomposition.lean}, namespace \texttt{EarDecomposition}, 5{,}373 lines, 254{,}907 bytes) of classical connectivity structure theory for finite simple graphs on $\mathrm{Fin}\,n$. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe} code, and no custom axioms---we machine-check: (i)~finite simple graphs, walks, simple paths, simple cycles, bridges, cut-vertices, and the bridge--cycle characterization (\texttt{isBridge\_iff\_not\_on\_cycle}); (ii)~subgraphs, classical finite vertex and unordered-edge cardinalities, and cycle existence in 2-edge-connected graphs; (iii)~open and closed ear decompositions with the exact cyclomatic ear-count identity $k = |E| - |V| + 1$; (iv)~both versions of Whitney's ear decomposition theorem, characterizing 2-vertex-connected graphs ($n \ge 3$) via open ear decompositions (\texttt{twoVertConn\_iff\_open\_ear}) and 2-edge-connected graphs ($n \ge 2$) via closed ear decompositions (\texttt{twoEdgeConn\_iff\_closed\_ear}); (v)~Robbins' strong orientation theorem in both its $n \ge 2$ and connected $n \ge 1$ forms (\texttt{robbins\_theorem}, \texttt{robbins\_theorem\_ge1}); (vi)~the complete block--cut decomposition theory, including at-most-one-vertex block intersections, unique edge partitioning into blocks, the three-way block classification, the cut-vertex characterization (\texttt{cutVertex\_iff\_in\_two\_blocks}), block--cut acyclicity (\texttt{blockCut\_acyclic}), and block--cut connectedness (\texttt{blockCut\_connected}); and (vii)~concrete kernel-verified witnesses on $K_4$, the 6-vertex dumbbell graph, and the 5-vertex bowtie graph. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}

Ear decompositions, block--cut decompositions, and strong orientations form a tightly unified core of structural graph theory. Whitney~\cite{whitney1932} proved that 2-vertex-connected graphs are precisely those built from a cycle by repeatedly attaching internally disjoint paths (open ears), and the analogous characterization for 2-edge-connected graphs uses closed ears (allowing cycle attachments at a single vertex). Robbins~\cite{robbins1939} proved that a connected graph admits a strongly connected orientation if and only if it is bridgeless---a theorem whose proof becomes transparent once every closed ear is oriented consistently in sequence. Complementing these characterizations, every finite graph decomposes uniquely along its cut-vertices into inclusion-maximal biconnected subgraphs (blocks), whose incidence relation with cut-vertices forms an acyclic forest (and a tree when the graph is connected)~\cite{harary1969,bondymurty2008,diestel2017,west2001}.

This manuscript documents a single-file, zero-import Lean~4.37.1 formalization (\texttt{EarDecomposition.lean}, namespace \texttt{EarDecomposition}). Every definition, combinatorial lemma, cardinality calculation, structure theorem, and finite witness is verified directly by the Lean~4.37.1 kernel~\cite{moura2021} using only Lean's core library. No external packages, no Mathlib imports, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe} definitions, and no custom axioms appear anywhere in the file. The complete compiler invocation metadata and \texttt{\#print axioms} audit for 30 key declarations are preserved in \texttt{anc/verification.log}.

\subsection*{Organization of the Formalization}
Table~\ref{tab:sections} summarizes the seven sections of \texttt{EarDecomposition.lean}.

\begin{table}[h]
\centering
\caption{Sections of \texttt{EarDecomposition.lean} (5{,}373 lines, 254{,}907 bytes).}
\label{tab:sections}
\small
\begin{tabular}{@{}cll@{}}
\toprule
Sec. & Line & Contents \\
\midrule
1 & 21 & List edge-pair utilities, \texttt{finList}, \texttt{finCard}, \texttt{edgeCardOf} \\
2 & 763 & Graphs, walks, paths, cycles, bridges, cut-vertices, \texttt{TwoEdgeConn}, \texttt{TwoVertConn} \\
3 & 1509 & Subgraphs, subgraph connectivity, cycle existence in 2EC graphs \\
4 & 1909 & Open/closed ear decompositions, ear-count identity, Whitney's theorems \\
5 & 3275 & Orientations, directed reachability, Robbins' strong orientation theorem \\
6 & 3728 & Blocks, edge partition, classification, cut-vertices, block--cut tree \\
7 & 4590 & Kernel-verified witnesses: $K_4$, dumbbell (6 verts), bowtie (5 verts) \\
\bottomrule
\end{tabular}
\end{table}

\section{Graphs, Paths, Cycles, Bridges, and Connectivity}
\label{sec:basics}

Section~1 develops self-contained list utilities without Mathlib: consecutive edge pairs (\texttt{edgePairs}), unordered and directed edge membership (\texttt{usesEdge}, \texttt{usesDirEdge}), wrap-around cycle edges (\texttt{cycleEdges}, \texttt{cycleUsesEdge}), first-occurrence search (\texttt{exists\_first\_mem}), canonical vertex enumeration (\texttt{finList n}), and unordered pair enumeration (\texttt{allUnorderedPairs n}). Under \texttt{open Classical}, we define finite vertex cardinality \texttt{finCard} and canonical unordered-edge cardinality \texttt{edgeCardOf} by filtering these duplicate-free lists. Key lemmas establish monotonicity, congruence, strict increase (\texttt{finCard\_lt\_of\_strict}), disjoint union additivity (\texttt{finCard\_or\_disjoint}, \texttt{edgeCardOf\_union\_disjoint}), and exact evaluation against explicit duplicate-free lists (\texttt{finCard\_eq\_list\_length}, \texttt{edgeCardOf\_eq\_list\_length}).

Section~2 defines a finite simple graph on $\mathrm{Fin}\,n$ as a structure \texttt{Graph n} carrying an adjacency relation $\mathrm{adj} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Prop}$ with symmetry and looplessness, together with extensionality (\texttt{Graph.ext}). Consecutive adjacency along a list is captured by an inductive predicate \texttt{IsChain}. Walks (\texttt{IsWalk}), reachability (\texttt{Reach}), simple paths (\texttt{IsPath}, requiring \texttt{Nodup}), and simple cycles (\texttt{IsCycle}, requiring length $\ge 3$, \texttt{Nodup}, chaining, and wrap-around adjacency from last to head) satisfy the expected reversal, splitting, shortcutting (\texttt{Reach.iff\_exists\_path}), and cycle-rotation lemmas.

Edge deletion (\texttt{delEdge G u v}) and vertex deletion (\texttt{delVert G w}) define bridges and cut-vertices:
\begin{itemize}
\item $\mathrm{IsBridge}\,G\,u\,v \;\equiv\; G.\mathrm{adj}\,u\,v \land \neg \mathrm{Reach}\,(\mathrm{delEdge}\,G\,u\,v)\,u\,v$.
\item $\mathrm{IsCutVertex}\,G\,w \;\equiv\; \exists u,v,\; u \ne w \land v \ne w \land \mathrm{Reach}\,G\,u\,v \land \neg \mathrm{Reach}\,(\mathrm{delVert}\,G\,w)\,u\,v$.
\item $\mathrm{TwoEdgeConn}\,G \;\equiv\; 2 \le n \land \mathrm{Connected}\,G \land \forall u,v,\; \neg \mathrm{IsBridge}\,G\,u\,v$.
\item $\mathrm{TwoVertConn}\,G \;\equiv\; 3 \le n \land \mathrm{Connected}\,G \land \forall w,\; \neg \mathrm{IsCutVertex}\,G\,w$.
\end{itemize}
A variant \texttt{TwoEdgeConnGe1} allows the trivial one-vertex graph $K_1$. Both local and global disconnection formulations are proved equivalent (\texttt{isBridge\_iff\_disconnects\_pair}, \texttt{isBridge\_iff\_delEdge\_disconnected}, \texttt{isCutVertex\_iff\_delVert\_disconnected}).

\begin{theorem}[Bridge--Cycle Characterization, \texttt{isBridge\_iff\_not\_on\_cycle}]
For every graph $G$ on $\mathrm{Fin}\,n$ and vertices $u, v \in \mathrm{Fin}\,n$,
\[
\mathrm{IsBridge}\,G\,u\,v \iff G.\mathrm{adj}\,u\,v \land \neg \exists c,\; \mathrm{IsCycle}\,G\,c \land \mathrm{cycleUsesEdge}\,c\,u\,v.
\]
\end{theorem}
\begin{proof}
If $\{u,v\}$ lies on a simple cycle $c$, deleting $\{u,v\}$ from $c$ leaves an alternate walk between $u$ and $v$ (\texttt{cycle\_gives\_alt\_reach}). Conversely, if $v$ reaches $u$ in $\mathrm{delEdge}\,G\,u\,v$, shortcutting yields a simple path $p$ from $v$ to $u$ avoiding $\{u,v\}$. Since $p$ cannot have length $1$ ($u \ne v$) or length $2$ (which would use the deleted edge), $|p| \ge 3$; closing $p$ with the edge $\{u,v\}$ produces a simple cycle containing $\{u,v\}$.
\end{proof}

We also establish \texttt{TwoVertConn.twoEdgeConn}: every 2-vertex-connected graph ($n \ge 3$) is 2-edge-connected (if $\{u,v\}$ were a bridge, picking a third vertex $w \notin \{u,v\}$ and considering which side of the bridge $w$ reaches exhibits $u$ or $v$ as a cut-vertex).

\section{Subgraphs and Cycle Existence}
\label{sec:subgraphs}

Section~3 introduces \texttt{Subgraph G}, bundling a vertex predicate $\mathrm{verts}$, a symmetric loopless edge predicate $\mathrm{edges}$ with endpoints in $\mathrm{verts}$, and containment in $G.\mathrm{adj}$. We equip subgraphs with inclusion (\texttt{Subgraph.le}), antisymmetry, extensionality, binary union, \texttt{topSubgraph G}, \texttt{cycleSubgraph}, \texttt{pathSubgraph}, \texttt{vertSubgraph}, and \texttt{edgeSubgraph}. Subgraph connectivity predicates \texttt{SubConnected}, \texttt{NoSubCutVertex}, \texttt{SubTwoEdgeConn}, and \texttt{SubTwoVertConn} agree with their graph-level counterparts on \texttt{topSubgraph G} (\texttt{subTwoVertConn\_top\_iff}, \texttt{subTwoEdgeConn\_top\_iff}).

Because a 2-edge-connected graph has $n \ge 2$, is connected, and has no bridges, it contains at least one edge $\{a, b\}$; applying \texttt{isBridge\_iff\_not\_on\_cycle} immediately yields \texttt{TwoEdgeConn.exists\_cycle}: every 2-edge-connected graph contains a simple cycle.

\section{Ear Decompositions and Whitney's Theorems}
\label{sec:whitney}

Let $\mathrm{isInternal}\,p\,x$ denote membership of $x$ in $p.\mathrm{tail}.\mathrm{dropLast}$ (vertices strictly between the head and last element of $p$).

\begin{definition}[Open and Closed Ear Steps]
Relative to a subgraph $H$ of $G$:
\begin{itemize}
\item An \emph{open ear} (\texttt{IsOpenEar H u v p}) is a simple path $p$ from $u$ to $v$ with $u \ne v$, $u, v \in H.\mathrm{verts}$, all internal vertices outside $H.\mathrm{verts}$, and all edges outside $H.\mathrm{edges}$.
\item A \emph{closed ear step} (\texttt{IsClosedEarStep H p}) is either an open ear, or a closed cycle ear $p = c \mathbin{+\!\!+} [u]$ where $c$ is a simple cycle starting at $u \in H.\mathrm{verts}$ with all vertices in $c.\mathrm{tail}$ outside $H.\mathrm{verts}$.
\end{itemize}
\end{definition}

By \texttt{closedEar\_edge\_disjoint}, every edge of a closed cycle ear has at least one endpoint in $c.\mathrm{tail}$ and is therefore automatically disjoint from $H.\mathrm{edges}$. Inductive predicates \texttt{IsClosedEarDecomp H k} and \texttt{IsOpenEarDecomp H k} start from a single cycle ($k = 1$) and append $k - 1$ ear steps via \texttt{addEarSubgraph}; setting $H = \mathrm{topSubgraph}\,G$ gives \texttt{HasClosedEarDecomp G k} and \texttt{HasOpenEarDecomp G k}. Every open ear decomposition embeds directly into a closed ear decomposition (\texttt{IsOpenEarDecomp.toClosed}).

\begin{theorem}[Cyclomatic Ear-Count Identity]
For every closed ear decomposition \texttt{IsClosedEarDecomp H k},
\[
|E(H)| + 1 = |V(H)| + k \quad (\text{\normalfont\texttt{IsClosedEarDecomp.ear\_count}}).
\]
Consequently, for any graph-covering closed or open ear decomposition of $G$ on $\mathrm{Fin}\,n$ with $k$ ears, $k = |E(G)| - n + 1$ (\texttt{HasClosedEarDecomp.ear\_count}, \texttt{HasOpenEarDecomp.ear\_count}).
\end{theorem}
\begin{proof}
For the base cycle $c$ of length $m \ge 3$, $|V| = m = |E|$, giving $|E| + 1 = |V| + 1$. Each open ear of length $\ell$ (having $\ell + 1$ vertices) adds $\ell - 1$ new internal vertices and $\ell$ new edges (checked via \texttt{canonPair\_edgePairs\_nodup} and \texttt{edgeCardOf\_union\_disjoint}); each closed cycle ear of length $m$ adds $m - 1$ new vertices and $m$ new edges. In both cases $|E| - |V|$ increases by exactly~$1$.
\end{proof}

To prove both directions of Whitney's theorems, Section~4 establishes:
\begin{enumerate}
\item \emph{Preservation:} Appending an open ear preserves \texttt{SubTwoVertConn} (\texttt{IsOpenEarDecomp.subTwoVertConn}), and appending a closed ear preserves \texttt{SubTwoEdgeConn} (\texttt{IsClosedEarDecomp.subTwoEdgeConn}).
\item \emph{Ear extraction from a proper subgraph:} If $H \ne \mathrm{topSubgraph}\,G$, either $H$ omits an edge between two vertices of $H$ (giving a single-edge chord ear immediately), or $H$ omits a vertex $y \notin H.\mathrm{verts}$ adjacent to some $u \in H.\mathrm{verts}$.
  \begin{itemize}
  \item Under \texttt{TwoVertConn G} (\texttt{exists\_open\_ear\_of\_proper}), deleting $u$ still connects $y$ to another vertex $z \in H.\mathrm{verts}$ (since $|V(H)| \ge 3$ and $u$ is not a cut-vertex of $G$). Taking the first-hit prefix into $H.\mathrm{verts}$ yields a simple path from $y$ to some $v \in H.\mathrm{verts}$ with $v \ne u$; prepending $u$ yields an open ear from $u$ to $v$.
  \item Under \texttt{TwoEdgeConn G} (\texttt{exists\_closed\_ear\_of\_proper}), deleting the edge $\{u, y\}$ still connects $y$ to $u$. Taking the first-hit prefix of this path into $H.\mathrm{verts}$ gives a simple path ending at some $v \in H.\mathrm{verts}$. If $v \ne u$, prepending $u$ gives an open ear; if $v = u$, prepending $u$ closes a simple cycle through $y$, giving a closed ear step.
  \end{itemize}
\item \emph{Termination measure:} Each ear step strictly increases $|V(H)| + |E(H)|$ (\texttt{addEar\_measure\_lt}), bounded above by $n + |E(G)|$.
\end{enumerate}

\begin{theorem}[Whitney's Open Ear Decomposition Theorem, \texttt{twoVertConn\_iff\_open\_ear}]
For every finite simple graph $G$ on $\mathrm{Fin}\,n$,
\[
\mathrm{TwoVertConn}\,G \iff \exists k,\; \mathrm{HasOpenEarDecomp}\,G\,k.
\]
\end{theorem}

\begin{theorem}[Whitney's Closed Ear Decomposition Theorem, \texttt{twoEdgeConn\_iff\_closed\_ear}]
For every finite simple graph $G$ on $\mathrm{Fin}\,n$,
\[
\mathrm{TwoEdgeConn}\,G \iff \exists k,\; \mathrm{HasClosedEarDecomp}\,G\,k.
\]
\end{theorem}

We also record the $n \ge 1$ variant \texttt{twoEdgeConnGe1\_iff\_n1\_or\_closed\_ear}.

\section{Robbins' Strong Orientation Theorem}
\label{sec:robbins}

An orientation of $G$ (\texttt{Orientation G}) assigns a binary relation $\mathrm{dir}$ contained in $G.\mathrm{adj}$ that is asymmetric and covers every edge in at least one direction; \texttt{SubOrientation H} does the same on a subgraph $H$. Directed reachability \texttt{DirReach R} is the reflexive--transitive closure of $R$, and an orientation $D$ is \emph{strongly connected} (\texttt{StronglyConnected D}) if $\mathrm{DirReach}\,D.\mathrm{dir}\,u\,v$ holds for all $u, v \in \mathrm{Fin}\,n$.

The key inductive engine combines Section~4's closed ear decompositions with one-way orientation along each ear:
\begin{itemize}
\item \emph{Base cycle} (\texttt{cycle\_subOrientation\_strong}): orienting the directed pairs of a simple cycle $c$ (plus the wrap-around edge) yields a valid asymmetric orientation (using \texttt{edgePairs\_no\_reverse\_of\_nodup}) in which every vertex reaches every other vertex around the cycle.
\item \emph{Closed ear step} (\texttt{addClosedEar\_subOrientation\_strong}): given a strongly connected orientation of $H$ and a closed ear step $p$ attached at endpoints $u, v \in H.\mathrm{verts}$ (possibly $u = v$), orienting every consecutive edge along $p$ in the forward direction preserves asymmetry (since $p$'s edges are disjoint from $H$) and strong connectivity: every new internal vertex $x$ is reachable from $u$ along the prefix of $p$, reaches $v$ along the suffix of $p$, and $H$ connects all pairs of vertices in $H.\mathrm{verts}$.
\end{itemize}
By induction (\texttt{IsClosedEarDecomp.exists\_strong\_subOrientation}), every closed ear decomposition induces a strongly connected orientation. For the converse (\texttt{stronglyConnected\_implies\_bridgeless}), strong connectivity implies undirected connectivity immediately; moreover, if $\{u, v\}$ were a bridge, orienting it say $u \to v$ prevents any directed walk from $v$ to $u$ from crossing $\{u, v\}$ in reverse, so projecting that directed walk to an undirected walk in $\mathrm{delEdge}\,G\,u\,v$ contradicts the bridge hypothesis.

\begin{theorem}[Robbins' Strong Orientation Theorem, \texttt{robbins\_theorem}]
For every finite simple graph $G$ on $\mathrm{Fin}\,n$ with $n \ge 2$,
\[
(\exists D : \mathrm{Orientation}\,G,\; \mathrm{StronglyConnected}\,D) \iff \mathrm{TwoEdgeConn}\,G.
\]
\end{theorem}

A connected $n \ge 1$ variant (\texttt{robbins\_theorem\_ge1}) handles the trivial case $n = 1$ with the empty orientation.

\section{Block--Cut Decomposition}
\label{sec:blocks}

Section~6 defines a subgraph $B$ of $G$ to be \emph{biconnected} (\texttt{IsBiconnectedSub B}) if it has at least one vertex, is connected, and has no cut-vertex of its own (thus including $K_1$, $K_2$, and all 2-vertex-connected subgraphs). A \emph{block} (\texttt{IsBlock G B}) is an inclusion-maximal biconnected subgraph of $G$.

The formalization establishes all fundamental structural theorems of the block--cut decomposition:
\begin{enumerate}
\item \emph{At-most-one-vertex overlap} (\texttt{blocks\_share\_at\_most\_one}): if two biconnected subgraphs share two distinct vertices, their union is biconnected (\texttt{isBiconnectedSub\_union\_of\_share\_two}). Hence distinct blocks share at most one vertex.
\item \emph{Extension and edge partition} (\texttt{exists\_block\_extending}, \texttt{exists\_unique\_block\_of\_edge}): induction on the finite slack $n + |E(G)| - (|V(B_0)| + |E(B_0)|)$ extends any biconnected subgraph to a block. Applying this to \texttt{edgeSubgraph hadj} proves that every edge of $G$ belongs to a unique block.
\item \emph{Induced subgraphs} (\texttt{block\_induced\_on\_verts}): every block contains all edges of $G$ between vertices in its vertex set.
\item \emph{Block classification} (\texttt{block\_classification}): every block $B$ satisfies exactly one of: (a)~$|V(B)| = 1, |E(B)| = 0$ (isolated vertex), (b)~$|V(B)| = 2, |E(B)| = 1$ (bridge edge), or (c)~$\mathrm{SubTwoVertConn}\,B$.
\item \emph{Cut-vertex characterization} (\texttt{cutVertex\_iff\_in\_two\_blocks}): a vertex $w$ is a cut-vertex of $G$ if and only if $w$ belongs to at least two distinct blocks of $G$. The forward direction takes a simple path between vertices separated by $w$, chooses the edges immediately entering and leaving $w$, and observes that their unique blocks must be distinct (otherwise \texttt{union\_with\_avoiding\_path\_biconnected} or connectivity inside the block would bypass $w$). The reverse direction (\texttt{shared\_vertex\_is\_cutVertex}) shows that any vertex shared by two distinct blocks separates any two vertices unique to each block.
\item \emph{Block--cut acyclicity} (\texttt{blockCut\_acyclic}): there is no alternating cycle of length $k \ge 2$ consisting of pairwise distinct blocks $B_0, \dots, B_{k-1}$ and pairwise distinct vertices $v_0, \dots, v_{k-1}$ with $v_i \in B_i \cap B_{(i+1) \bmod k}$. The union $U = \bigcup_i B_i$ would otherwise be biconnected (removing any single vertex $w$ leaves at most one $v_i$ disabled, and the remaining chain of blocks stays connected around the cycle), forcing $B_0 = U = B_1$ by maximality, a contradiction.
\item \emph{Block--cut connectedness} (\texttt{blockCut\_connected}): when $G$ is connected, any two blocks are joined by a finite alternating chain \texttt{BlockCutConn} of blocks sharing vertices.
\end{enumerate}

\section{Concrete Kernel-Verified Witnesses}
\label{sec:witnesses}

Section~7 constructs three concrete graphs and proves all structural properties purely in the Lean kernel (using explicit case-splitting helpers \texttt{fin4\_cases}, \texttt{fin5\_cases}, and \texttt{fin6\_cases}, with no \texttt{native\_decide}):
\begin{itemize}
\item \textbf{Complete graph $K_4$ (\texttt{K4}, 4 vertices, 6 edges):} We prove \texttt{k4\_twoVertConn}, \texttt{k4\_twoEdgeConn}, an explicit 3-ear open ear decomposition (\texttt{k4\_has\_open\_ear}: cycle $[0,1,2]$, open ear $[0,3,2]$, chord $[1,3]$), the cyclomatic count $3 = 6 - 4 + 1$ (\texttt{k4\_ear\_count}), and an explicit strongly connected orientation (\texttt{k4Orient}, \texttt{k4\_strong\_orientation}).
\item \textbf{Dumbbell graph (\texttt{dumbbell}, 6 vertices, 7 edges):} Triangles $\{0,1,2\}$ and $\{3,4,5\}$ joined by bridge $\{2,3\}$. We prove connectivity (\texttt{dumbbell\_connected}), the invariant showing $\{2,3\}$ is a bridge (\texttt{dumbbell\_bridge\_23}), failure of 2-edge- and 2-vertex-connectivity, nonexistence of any strongly connected orientation via Robbins' theorem (\texttt{dumbbell\_no\_strong\_orientation}), cut-vertices $2$ and $3$, and the complete decomposition into three distinct blocks with edge counts $3 + 1 + 3 = 7$ (\texttt{dumbbell\_block\_cut\_summary}).
\item \textbf{Bowtie graph (\texttt{bowtie}, 5 vertices, 6 edges):} Triangles $\{0,1,2\}$ and $\{2,3,4\}$ sharing cut-vertex $2$. This separates 2-edge-connectivity from 2-vertex-connectivity: we construct a 2-ear closed ear decomposition (\texttt{bowtie\_has\_closed\_ear}), deduce \texttt{bowtie\_twoEdgeConn} from Whitney's closed theorem, verify $2 = 6 - 5 + 1$ (\texttt{bowtie\_ear\_count}), exhibit a strongly connected orientation (\texttt{bowtie\_strong\_orientation}), prove $2$ is a cut-vertex, deduce via Whitney's open theorem that \emph{no} open ear decomposition exists (\texttt{bowtie\_no\_open\_ear}), and certify the two triangle blocks sharing vertex~$2$ (\texttt{bowtie\_block\_cut\_summary}).
\end{itemize}

\section{Verification and Axiom Audit}
\label{sec:verification}

Running \texttt{/Users/jadenwong/.elan/bin/lean EarDecomposition.lean} with Lean~4.37.1 (commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}, Release, \texttt{arm64-apple-darwin24.6.0}) exits with status~0, zero errors, and zero warnings. A lexical scan confirms zero imports and zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, \texttt{unsafe}, or \texttt{\#print} directives in the final file.

The full verification transcript in \texttt{anc/verification.log} (recorded \texttt{2026-12-29T09:20:03Z}) audits 30 representative declarations spanning Sections~2--7 via \texttt{\#print axioms}. All 30 declarations depend exclusively on Lean's three standard axioms: \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. No custom axioms and no trust-boundary reduction axioms appear. Table~\ref{tab:axioms} lists all 30 audited declarations.

\begin{table}[h]
\centering
\caption{Summary of all 30 declarations audited in \texttt{anc/verification.log} (all under namespace \texttt{EarDecomposition}). Every declaration depends only on \texttt{[propext, Classical.choice, Quot.sound]}.}
\label{tab:axioms}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Sec. & Declaration & Standard axioms \\
\midrule
2 & \texttt{isBridge\_iff\_delEdge\_disconnected} & \texttt{propext, Classical.choice, Quot.sound} \\
2 & \texttt{isBridge\_iff\_not\_on\_cycle} & \texttt{propext, Classical.choice, Quot.sound} \\
2 & \texttt{isCutVertex\_iff\_delVert\_disconnected} & \texttt{propext, Classical.choice, Quot.sound} \\
2 & \texttt{TwoVertConn.twoEdgeConn} & \texttt{propext, Classical.choice, Quot.sound} \\
3 & \texttt{TwoEdgeConn.exists\_cycle} & \texttt{propext, Classical.choice, Quot.sound} \\
4 & \texttt{IsClosedEarDecomp.ear\_count} & \texttt{propext, Classical.choice, Quot.sound} \\
4 & \texttt{HasOpenEarDecomp.ear\_count} & \texttt{propext, Classical.choice, Quot.sound} \\
4 & \texttt{IsOpenEarDecomp.subTwoVertConn} & \texttt{propext, Classical.choice, Quot.sound} \\
4 & \texttt{IsClosedEarDecomp.subTwoEdgeConn} & \texttt{propext, Classical.choice, Quot.sound} \\
4 & \texttt{exists\_open\_ear\_of\_proper} & \texttt{propext, Classical.choice, Quot.sound} \\
4 & \texttt{exists\_closed\_ear\_of\_proper} & \texttt{propext, Classical.choice, Quot.sound} \\
4 & \texttt{twoVertConn\_iff\_open\_ear} & \texttt{propext, Classical.choice, Quot.sound} \\
4 & \texttt{twoEdgeConn\_iff\_closed\_ear} & \texttt{propext, Classical.choice, Quot.sound} \\
5 & \texttt{IsClosedEarDecomp.exists\_strong\_subOrientation} & \texttt{propext, Classical.choice, Quot.sound} \\
5 & \texttt{stronglyConnected\_implies\_bridgeless} & \texttt{propext, Classical.choice, Quot.sound} \\
5 & \texttt{robbins\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
5 & \texttt{robbins\_theorem\_ge1} & \texttt{propext, Classical.choice, Quot.sound} \\
6 & \texttt{blocks\_share\_at\_most\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
6 & \texttt{exists\_unique\_block\_of\_edge} & \texttt{propext, Classical.choice, Quot.sound} \\
6 & \texttt{block\_classification} & \texttt{propext, Classical.choice, Quot.sound} \\
6 & \texttt{cutVertex\_iff\_in\_two\_blocks} & \texttt{propext, Classical.choice, Quot.sound} \\
6 & \texttt{blockCut\_acyclic} & \texttt{propext, Classical.choice, Quot.sound} \\
6 & \texttt{blockCut\_connected} & \texttt{propext, Classical.choice, Quot.sound} \\
7 & \texttt{k4\_has\_open\_ear} & \texttt{propext, Classical.choice, Quot.sound} \\
7 & \texttt{k4\_ear\_count} & \texttt{propext, Classical.choice, Quot.sound} \\
7 & \texttt{k4\_strong\_orientation} & \texttt{propext, Classical.choice, Quot.sound} \\
7 & \texttt{dumbbell\_no\_strong\_orientation} & \texttt{propext, Classical.choice, Quot.sound} \\
7 & \texttt{dumbbell\_block\_cut\_summary} & \texttt{propext, Classical.choice, Quot.sound} \\
7 & \texttt{bowtie\_has\_closed\_ear} & \texttt{propext, Classical.choice, Quot.sound} \\
7 & \texttt{bowtie\_no\_open\_ear} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI Disclosure}
This manuscript and its accompanying Lean~4.37.1 formalization (\texttt{EarDecomposition.lean}) were produced with the assistance of Google's Gemini (Antigravity) AI system and mechanically verified using the Lean~4.37.1 proof assistant (Lean FRO). No human author claims intellectual authorship; Jaden Wong acts solely as the submitting contributor and sponsor. All formal proofs were checked directly by the Lean~4.37.1 kernel with zero errors, zero warnings, zero \texttt{sorry}s, and only standard Lean axioms, as documented in \texttt{anc/verification.log}.

\end{document}